%% file: manuscript.tex
\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Depth-one fidelity bounds for classical replacement noise: a four-qubit thermal certificate},pdfauthor={Mark Gladden},pdfsubject={Quantum channels and a finite thermal-state preparation certificate}}
\graphicspath{{figures/}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newtheorem{proposition}{Proposition}
\theoremstyle{definition}\newtheorem{definition}{Definition}
\DeclareMathOperator{\tr}{tr}

\DeclareMathOperator{\Id}{Id}

\newcommand{\C}{\mathbb C}

\newcommand{\D}{\mathcal D}
\newcommand{\T}{\mathcal T}
\newcommand{\Iset}{\mathcal I}
\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left\lvert#1\right\rvert}
\newcommand{\scopeflag}{\colorbox{yellow!35}{\strut\textbf{Analytic bridge, not a Lean theorem.}}}
\title{Depth-one fidelity bounds for classical replacement noise:\\a four-qubit thermal certificate}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{17 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
We bound overlap with entangled targets after input-independent classical replacement noise and a fixed, label-independent, disjoint layer of one- or two-qubit unitaries. For any pure target with a maximally mixed one-qubit marginal, unconditional reset floors $p_i\ge p_*$ imply overlap at most $1-3p_*/4$. The mask may be arbitrarily correlated; the input may be entangled across all physical qubits, including arbitrarily many noisy auxiliaries, and final discarding retains a fixed register. Floors are componentwise when classical randomization also changes cleanup. Separate state-uniform effect bounds for opposite-input channels induced by the same unitary remove an earlier exterior-conditional premise. For independent depolarization this recovers the ceiling previously observed numerically by Ali, Scala, and Lupo in their deterministic one-ancilla comparison, now with a uniform operator proof and fully noisy circuit application. Applied to the four-site XX Gibbs state studied by Cao and Zhu, the bound gives half trace distance greater than $41/500$ at inverse temperature $2$ and depolarizing noise $p=1/5$, certified by exact rational arithmetic. Two correlated-mask examples illustrate the weaker hypothesis, not competitive bound strength: their all-retained versions admit stronger elementary norm bounds. The retained Lean companion verifies specified canonical-channel and finite-Gibbs interfaces; the circuit theorem and marginal extension remain analytical. No physical-optimum or deeper-layer claim is made.
\end{abstract}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
Independent noise may leave a state entangled while preventing its preparation by a restricted recovery circuit. The relevant comparison is then not with separable states, but with the image of a specified noisy preparation model. We study a finite version of this question: arbitrary inputs first suffer independent depolarization, after which a single disjoint layer of unitary gates on at most two qubits is available. All auxiliaries are noisy too. The input may already contain arbitrary entanglement, so an entanglement witness alone does not resolve this preparation problem.

The constant in this bound has a direct antecedent. Ali, Scala, and Lupo~\cite{ASL25}, in their numerical optimization comparison of deterministic correction (Sec.~III.C and Fig.~7), report that one ancillary qubit does not improve entanglement fidelity over the unencoded value. Their encoder and decoder are optimized independently. In their notation $q_r=1-p$, and the unencoded value $(1+3q_r)/4$ is exactly $1-3p/4$. Their Fig.~7 plots the depolarizing comparison for $q_r\in[1/3,1]$, corresponding to $p\in[0,2/3]$; the proof here covers all $p\in[0,1]$. An arbitrary encoder acting on a Bell signal--reference pair and a pure ancilla produces an admissible state $\eta_{ACR}$ in our local relaxation; their independently chosen decoder is its arbitrary $U$. Their protected reference is covered by this local relaxation. The physical class in Definition~\ref{def:class} additionally requires noise on every retained wire. The deterministic one-ancilla no-improvement principle is thus an antecedent, while our contribution is a uniform operator proof and its fully noisy circuit application.

Our emphasis is the uniform operator statement behind a finite circuit application. For the two channels obtained from the same two-qubit unitary by placing $I/2$ in opposite input slots and retaining the same output, two Bell-target effects sum to at most $5I/4$. The state shared by the two inputs and the reference is arbitrary. The proof keeps the common output rotation and the two-dimensional target Schmidt subspace explicit. It uses the canonical decomposition of Kraus and Cirac~\cite{KC01} and the forward unistochastic-channel coefficients of Musz, Ku\'s, and \.Zyczkowski~\cite{MKZ13}, followed by an elementary coefficient estimate. These established tools let us keep the relation between the two channels explicit.

This estimate bounds the two single-replacement terms in the depolarizing channel. The remaining terms have immediate bounds, giving $1-3p/4$. A gate with both outputs retained requires a separate argument. Its stronger bound $(1-p/2)^2$ also follows directly from King's maximal-output-norm multiplicativity~\cite{KING03}; we include an elementary proof to keep all retained-output patterns visible.

The concrete target is a Gibbs state of the four-site XX cycle. Cao and Zhu~\cite{CZ05} derived its spectrum, ground vector, and partition function at the corresponding zero-field normalization. Thermal entanglement in this and related spin models is also established~\cite{GTB05,AHJ20}. We use their spectral solution to compare the Gibbs state with the image of the noisy depth-one circuit class. The resulting one-sided rational certificate addresses restricted preparation rather than the presence of thermal entanglement.

The model differs from deterministic LOCC purification~\cite{SHORT09}, product-input cooling~\cite{RAEISI21}, and conditional many-copy purification~\cite{YAO25}. Free-component bounds~\cite{FL22} and fixed-encoding recovery optimization~\cite{FSW08} do not supply the coupled-channel estimate directly. Unlike repeated-noise reversible-computation models~\cite{ABIN96}, we allow just one initial noise step and draw no general depth or rate conclusion.

Sections~\ref{sec:paired}--\ref{sec:blocks} prove the operator estimate and circuit reduction. Section~\ref{sec:correlated} extends the result to arbitrary input-independent replacement masks using unconditional reset marginals; its earlier conditional criterion is retained for comparison. Section~\ref{sec:thermal} gives the thermal certificate. Operational boundaries and formal coverage are separated in Sections~\ref{sec:scope}--\ref{sec:verification}.

\section{Model and finite conclusions}\label{sec:model}
We use the Pauli matrices $X,Y,Z$ with eigenvalues $\pm1$. A state is a positive trace-one operator. For a pure target projector $Q$, its acceptance or overlap in $\rho$ is $\tr(Q\rho)$, with no square root. The distance convention is
\begin{equation}\label{eq:distance}
 d(\rho,\tau)=\frac12\norm{\rho-\tau}_1.
\end{equation}
The noise parameter $p$ lies in $[0,1]$, and
\begin{equation}\label{eq:noise}
 \D_p=(1-p)\Id+p\T,\qquad \T(X)=\tr(X)I/2.
\end{equation}
In particular $p=0$ is noiseless and $p=1$ is complete replacement. The four Pauli error probabilities are $1-3p/4,p/4,p/4,p/4$.

\begin{definition}[Allowed output class]\label{def:class}
For $m$ retained qubits, $\Iset_p^{(1)}(m)$ consists of classical convex mixtures of states
\begin{equation}\label{eq:class}
 \tau=\tr_E\!\left[U\D_p^{\otimes N}(\omega)U^*\right],
 \qquad N\ge m,
\end{equation}
where $\omega$ is any $N$-qubit state, $U=\bigotimes_b U_b$ is a disjoint layer of unitaries on blocks of size one or two, and the retained register is fixed before execution. The register labels are identified with the same $m$ output factors in each mixture component. No spatial restriction is placed on which two qubits share a block.
\end{definition}
Every physical input in~\eqref{eq:class}, including auxiliary qubits, passes through its own $\D_p$. Identity gates and an empty layer are allowed. There is no fresh clean input after the noise, reset, measurement, postselection, or outcome-dependent choice of outputs. Classical randomization is independent of measurement outcomes; it does not make replacement branches observable. Figure~\ref{fig:model} summarizes the class.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure1_model.pdf}
\caption{The allowed order of operations. All wires begin in one arbitrary correlated state and all undergo independent $\D_p$. A single disjoint unitary layer can include a block with one retained output, a block with both outputs retained, and singleton blocks. Crossings or long-range pairs do not add layers. The final trace and fixed retained wires define the output. The replacement expansion used in the proof is not a measurement protocol.}\label{fig:model}
\end{figure}

\begin{theorem}[Depth-one fidelity bound]\label{thm:main}
Let $Q=\ket{\psi}\bra{\psi}$ be a pure target on $m$ qubits, and suppose at least one retained qubit $B$ has marginal $\tr_{\overline B}Q=I_B/2$. For every $p\in[0,1]$ and every $\tau\in\Iset_p^{(1)}(m)$,
\begin{equation}\label{eq:ceiling}
 \tr(Q\tau)\le 1-\frac{3p}{4}.
\end{equation}
Consequently, for any $m$-qubit target state $\rho$,
\begin{equation}\label{eq:witness}
 d(\rho,\tau)\ge \tr(Q\rho)-1+\frac{3p}{4}.
\end{equation}
\end{theorem}
The target $\rho$ in~\eqref{eq:witness} need not be pure. Only the witness $Q$ must be pure with the specified cut. Operationally, the two-outcome test $\{Q,I-Q\}$ accepts $\rho$ more often than any allowed output whenever this lower bound is positive. A negative right-hand side is replaced by the trivial distance bound zero. Attainment in the full physical class is a separate question.

For the application, label the four vertices of a square cyclically by $0,1,2,3$, and set
\begin{equation}\label{eq:H}
 H=-\sum_{(j,k)\in\mathcal E}(X_jX_k+Y_jY_k),\quad
 \mathcal E=\{01,12,23,30\}.
\end{equation}
This is the open $2\times2$ square graph, equivalently a four-cycle, with four bonds, zero field, and no additional edges. Define $\rho_\beta=e^{-\beta H}/Z_\beta$, where $Z_\beta=\tr(e^{-\beta H})$.

\begin{corollary}[Four-qubit thermal separation]\label{cor:thermal}
For the Hamiltonian~\eqref{eq:H}, inverse temperature $\beta=2$, and independent noise $p=1/5$, every $\tau\in\Iset_{1/5}^{(1)}(4)$ satisfies
\begin{equation}\label{eq:thermalgap}
 d(\rho_2,\tau)>\frac{41}{500}=0.082.
\end{equation}
\end{corollary}
The ground-state projector of~\eqref{eq:H} supplies $Q$. Its spectral data are the specialization $J=-2$, $B=0$ of Cao and Zhu~\cite[Eqs.~(4)--(6), (9)]{CZ05}, whose ladder operators obey $\sigma^\pm=(X\pm iY)/2$. We give an explicit reconstruction and exact rational enclosure in Section~\ref{sec:thermal} and the appendices. The statement concerns this finite Gibbs density matrix, not a marginal of an infinite-volume equilibrium state.

\section{The paired-channel operator estimate}\label{sec:paired}
Let $A,C$ be input qubits and $B,D$ output qubits of a fixed unitary $U:A\otimes C\to B\otimes D$. Retain $B$ in both maps:
\begin{equation}\label{eq:pairmaps}
\begin{aligned}
 \Lambda_A(x)&=\tr_D U(x\otimes I_C/2)U^*,\\
 \Lambda_C(x)&=\tr_D U(I_A/2\otimes x)U^*.
\end{aligned}
\end{equation}
These are trace-preserving unital qubit channels. They have different input slots but the same unitary and output. They are not, in general, complementary channels of a pure-environment Stinespring isometry: the inserted environment here is mixed.

Let $R$ be any reference Hilbert space and $Q$ a rank-one projector on $B\otimes R$ with $B$ marginal $I_B/2$. For a state $\eta$ on $A\otimes C\otimes R$, put
\begin{equation}\label{eq:branchaccept}
\begin{aligned}
 f_A&=\tr\!\left[Q(\Lambda_A\otimes\Id_R)(\eta_{AR})\right],\\
 f_C&=\tr\!\left[Q(\Lambda_C\otimes\Id_R)(\eta_{CR})\right].
\end{aligned}
\end{equation}
The same state $\eta$ occurs in both expressions. It is not assumed to factor, and the two reference marginals are not independent choices.

\begin{lemma}[Same-unitary paired estimate]\label{lem:paired}
For the maps~\eqref{eq:pairmaps} and any $Q,\eta$ as above,
\begin{equation}\label{eq:paired}
 f_A+f_C\le\frac54.
\end{equation}
Equivalently the sum of their lifted dual effects on $A\otimes C\otimes R$ is at most $5I/4$. The constant is attained when the reference is freely chosen.
\end{lemma}

\subsection{One common canonical reduction}
The two-qubit canonical form~\cite[Sec.~III and App.~A]{KC01} gives, up to a global phase,
\begin{equation}\label{eq:cartan}
\begin{aligned}
 U&=(L_B\otimes L_D)V(R_A\otimes R_C),\\
 V&=\exp[-i(\theta_xX\otimes X+\theta_yY\otimes Y
                  +\theta_zZ\otimes Z)].
\end{aligned}
\end{equation}
All $\theta_i$ are real. The argument needs no particular Weyl chamber, inverse angle formula, or nondegeneracy assumption. Appendix~\ref{app:canonical} recalls why all gates, including degenerate cases, are covered.

Because $I/2$ is invariant under local unitary conjugation, both input rotations can be absorbed into the one state $\eta$ as $R_A\otimes R_C\otimes I_R$. The factor $L_D$ disappears under partial trace. The remaining $L_B$ is common to both channels and is pulled back into the same target $Q$.

The cut condition means that there is an isometry $J:\C^2\to R$ for which
\begin{equation}\label{eq:BellJ}
 \ket{\psi}=(I_B\otimes J)\ket{\Phi},\qquad
 \ket{\Phi}=\frac{\ket{00}+\ket{11}}{\sqrt2}.
\end{equation}
Pulling back $L_B$ replaces $J$ by $J\overline{L_B}$, since $(L_B^*\otimes I)\ket{\Phi}=(I\otimes\overline{L_B})\ket{\Phi}$. This is an entrywise conjugate, not $L_B$ or $L_B^*$. In particular, both branch targets still use one isometry. Independent output rotations would change the problem.

\subsection{Forward channel coefficients}
Write $\sigma_x=X,\sigma_y=Y,\sigma_z=Z$ and
\begin{equation}\label{eq:cs}
 c_i=\cos(2\theta_i),\qquad s_i=\sin(2\theta_i).
\end{equation}
In the canonical frame, the dual maps obey
\begin{equation}\label{eq:damping}
\begin{aligned}
 \Lambda_A^*(\sigma_i)&=c_jc_k\sigma_i,\\
 \Lambda_C^*(\sigma_i)&=s_js_k\sigma_i,
 \qquad \{i,j,k\}=\{x,y,z\}.
\end{aligned}
\end{equation}
The cosine-product formula is the established forward unistochastic relation~\cite[Eq.~(19)]{MKZ13}, also printed in~\cite[Eq.~(33)]{PRZ19}. The opposite-input coefficients follow from the same conjugation. No inverse-coordinate formula from these sources is used.

For completeness, if $G^2=I$ and $GO=-OG$, then
\begin{equation}\label{eq:pauliconj}
 e^{i\theta G}Oe^{-i\theta G}
 =\cos(2\theta)O+i\sin(2\theta)GO.
\end{equation}
The three generators in~\eqref{eq:cartan} commute. Applying~\eqref{eq:pauliconj} twice gives, for example,
\begin{equation}\label{eq:Xconj}
\begin{aligned}
 V^*(X\otimes I)V={}&c_yc_zX\otimes I-c_ys_zY\otimes Z\\
 &+s_yc_zZ\otimes Y+s_ys_zI\otimes X.
\end{aligned}
\end{equation}
Taking the normalized partial trace on $C$ keeps the first term; tracing $A$ keeps the last. Cyclic permutations give~\eqref{eq:damping}. The mixed Pauli terms vanish against the inserted $I/2$. This calculation retains the relation between the two coefficient triples.

\subsection{Bell expansion and compression}
Set $P_R=JJ^*$ and $F_i=J\sigma_i^{\mathrm T}J^*$. Then
\begin{equation}\label{eq:Bellexpand}
 Q=\frac14\left(I_B\otimes P_R+
              \sum_i\sigma_i\otimes F_i\right).
\end{equation}
The transpose is essential, in particular $Y^{\mathrm T}=-Y$. Each $F_i$ is supported on $P_R$ and has norm one. The lifted sum of effects for~\eqref{eq:branchaccept} is
\begin{equation}\label{eq:M}
\begin{aligned}
 M={}&\frac12 I_{AC}\otimes P_R\\
 &+\frac14\sum_i
 \left(c_jc_k\sigma_i^A\otimes I_C
       +s_js_kI_A\otimes\sigma_i^C\right)\otimes F_i.
\end{aligned}
\end{equation}
It is positive because it is a sum of dual images of positive effects. All terms vanish on $A\otimes C\otimes P_R^\perp$. On the active reference subspace, the triangle inequality gives
\begin{equation}\label{eq:normM}
 \norm{M}\le\frac12+\frac14
          \sum_i\bigl(\abs{c_jc_k}+\abs{s_js_k}\bigr).
\end{equation}
For each pair of axes,
\begin{equation}\label{eq:scalarCS}
\begin{aligned}
 \abs{c_jc_k}+\abs{s_js_k}
 &\le\sqrt{c_j^2+s_j^2}\sqrt{c_k^2+s_k^2}\\
 &=1.
\end{aligned}
\end{equation}
Thus $0\le M\le5I/4$ and $\tr(\eta M)\le5/4$, proving the estimate. If $R$ is larger than two dimensions, compressing $\eta$ by $I_{AC}\otimes P_R$ gives a positive operator of trace at most one, not a renormalized state. Cross terms with the complement do not contribute. This also handles a trace-class state on an infinite-dimensional $R$; only the finite Schmidt range enters the effect.

\subsection{Attainment in the reference relaxation}
Take $U=I$, place a Bell state on $AR$, and choose any independent state on $C$. Then $\Lambda_A=\Id$ and $\Lambda_C=\T$, so $f_A=1$ and $f_C=1/4$. The paired constant is therefore sharp for arbitrary reference states. The same example, with noise on $A,C$ but not on the freely supplied reference, has acceptance $1-3p/4$.

This example does not prepare the reference through the physical noise required in Definition~\ref{def:class}. It proves sharpness of the relaxed local estimate, not of the fully noisy four-output problem. Numerical searches over physical gates cannot turn the distinction into an equality theorem.

\section{From one block to the full circuit}\label{sec:blocks}
Fix a retained qubit $B$ with target marginal $I_B/2$ and first fix one mixture component. Consider the disjoint block containing $B$. Every other block, including its input noises and any final partial traces, acts on other input factors. Those maps can be applied first, even for an initially entangled $\omega$. Trace-preserving operations on blocks with no retained output disappear under the final trace.

If the distinguished block has two inputs $A,C$ and one retained output, the intermediate state is some $\eta_{ACR}$, where $R$ contains the other retained outputs. We now allow $\eta$ to be arbitrary. This is a mathematical enlargement of the possible intermediate states. It does not insert a clean physical reference into the circuit.

\subsection{One retained output}
Expanding the two copies of~\eqref{eq:noise} gives four terms with weights $(1-p)^2,p(1-p),p(1-p),p^2$. Let $f_0$ be the no-replacement acceptance and $f_{AC}$ the double-replacement acceptance. The two single-replacement acceptances are exactly~\eqref{eq:branchaccept}. Hence
\begin{equation}\label{eq:weighted}
 \tr(Q\tau)=(1-p)^2 f_0+p(1-p)(f_A+f_C)+p^2f_{AC}.
\end{equation}
We have $f_0\le1$ and $f_A+f_C\le5/4$. Double replacement makes the block $I_{AC}/4$, independently of $R$. Unitarity preserves $I_{AC}/4$, so its retained output is $I_B/2$. Using~\eqref{eq:Bellexpand},
\begin{equation}\label{eq:double}
 f_{AC}=\tr\!\left[Q(I_B/2\otimes\eta_R)\right]
       =\frac14\tr(P_R\eta_R)\le\frac14.
\end{equation}
All weights are nonnegative. Substitution yields
\begin{equation}\label{eq:weightidentity}
 (1-p)^2+\frac54p(1-p)+\frac14p^2
 =1-\frac34p.
\end{equation}
Neither a product-state assumption nor a maximum-eigenvalue estimate on the two-input marginal was used.

The single-replacement outputs can, if desired, be realized together as the two marginals of
\begin{equation}\label{eq:joint}
 (\Lambda_A\otimes\Lambda_C\otimes\Id_R)(\eta_{ACR}).
\end{equation}
This construction applies the two maps to different input factors and leaves one common $R$. It is a comparison state, not a duplication of the physical circuit or of the reference. The paired proof requires more than the existence of~\eqref{eq:joint}: it uses the common-unitary coefficients.

\subsection{Both outputs retained}
When $B,D$ are both retained, one cannot put $D$ in an untouched reference while using the preceding proof. Let $R$ now mean the other outputs, and pull the complete target back through $U_{AC}$:
\begin{equation}\label{eq:pullback}
 Q'=(U^*\otimes I_R)Q(U\otimes I_R).
\end{equation}
It is a rank-one positive operator of trace one; its cuts need not be maximally mixed. The replacement map is self-adjoint for the trace pairing, and
\begin{equation}\label{eq:dualreplace}
\begin{aligned}
 (\T_A\otimes\Id)(Q')&=\tfrac12 I_A\otimes\tr_A Q',\\
 (\T_C\otimes\Id)(Q')&=\tfrac12 I_C\otimes\tr_C Q',\\
 (\T_A\T_C\otimes\Id_R)(Q')&=\tfrac14 I_{AC}\otimes\tr_{AC}Q'.
\end{aligned}
\end{equation}
Every partial trace on the right is positive with trace one, so its operator norm is at most one. The norms of the two single-replacement effects are at most $1/2$, and the double-replacement norm is at most $1/4$. Therefore
\begin{equation}\label{eq:both}
\begin{aligned}
 \tr(Q\tau)&\le(1-p)^2+p(1-p)+\frac{p^2}{4}\\
 &=\left(1-\frac p2\right)^2
 \le1-\frac{3p}{4}.
\end{aligned}
\end{equation}
The final difference is $p(1-p)/4\ge0$. This case uses purity but not the mixed-cut assumption.

King's theorem~\cite[Theorem~3, Eq.~(25)]{KING03} provides another proof of the first inequality in~\eqref{eq:both}. For a qubit, the maximal output operator norm of $\D_p$ is $1-p/2$. Multiplicativity, applied twice with the identity on the reference and with the Schatten exponent tending to infinity, bounds the complete output norm by $(1-p/2)^2$. Unitary conjugation preserves this norm, which bounds every rank-one overlap. The elementary calculation above makes the same bound transparent without importing multiplicativity as a premise.

\subsection{Singleton blocks and convex mixtures}
For a one-qubit block, pull its unitary back into $Q$. The distinguished target cut remains maximally mixed. No replacement contributes at most one; replacement contributes at most $1/4$ by~\eqref{eq:double}. The weighted bound is $(1-p)+p/4=1-3p/4$.

These three cases exhaust blocks of size at most two. Retaining the other output of a pair merely relabels $U$. Noisy auxiliaries change $\eta$ and the remaining register but not the estimate. Averaging over classical choices preserves an affine overlap bound. Finally, for states of equal trace and any effect $0\le Q\le I$,
\begin{equation}\label{eq:variational}
 \tr[Q(\rho-\tau)]\le\frac12\norm{\rho-\tau}_1.
\end{equation}
Together with~\eqref{eq:ceiling}, this proves Theorem~\ref{thm:main}. The factor $1/2$ in~\eqref{eq:variational} is the convention in~\eqref{eq:distance}, not an additional loss in the witness.

\input{correlated_main.tex}
\input{marginal_reset.tex}

\section{The known four-site XX state}\label{sec:thermal}
We reconstruct the finite data of Cao and Zhu~\cite{CZ05} in the normalization~\eqref{eq:H}. This makes the certificate independently reproducible and checks the signs and multiplicities on which the numerical threshold depends.

\subsection{Spectrum and the target cut}
On computational basis strings, $XX+YY$ exchanges unequal adjacent bits with coefficient $2$ and annihilates equal bits. Thus $H$ conserves excitation number. The zero- and four-excitation sectors each have eigenvalue zero. The one-excitation sector is $-2$ times the cycle adjacency matrix, with eigenvalues $-4,0,0,4$; global bit flip gives the same spectrum in the three-excitation sector.

In the two-excitation sector, the two alternating strings $0101,1010$ each connect to all four remaining weight-two strings, and there are no other connections. The matrix is $-2$ times the adjacency matrix of $K_{2,4}$. Its two nonzero eigenvalues are $\pm4\sqrt2$, and its kernel has dimension four. Consequently
\begin{equation}\label{eq:charpoly}
 \det(tI-H)=t^{10}(t-4)^2(t+4)^2(t^2-32).
\end{equation}
The full spectrum is recorded in Table~\ref{tab:spectrum}. This analytic sector decomposition supplies the complete-spectrum and uniqueness argument; checking one eigenvector alone would not do so.

\begin{table}[ht]
\centering
\caption{Spectrum of~\eqref{eq:H}, reproducing Cao and Zhu~\cite[Eqs.~(5)--(6)]{CZ05} at $J=-2,B=0$. The multiplicities sum to $16$.}\label{tab:spectrum}
\begin{tabular}{crl}\toprule
Energy & Multiplicity & Excitation sectors\\\midrule
$-4\sqrt2$ & 1 & 2\\
$-4$ & 2 & 1 and 3\\
$0$ & 10 & 0 through 4\\
$4$ & 2 & 1 and 3\\
$4\sqrt2$ & 1 & 2\\\bottomrule
\end{tabular}
\end{table}

The unique normalized ground vector is
\begin{equation}\label{eq:v}
\begin{aligned}
 \ket v={}&\frac12(\ket{0101}+\ket{1010})\\
 &+\frac{\sqrt2}{4}(\ket{0011}+\ket{0110}
                         +\ket{1001}+\ket{1100}).
\end{aligned}
\end{equation}
It is Cao and Zhu's $\ket{\psi_5}$~\cite[Eq.~(6)]{CZ05}. Its squared amplitudes sum to $2/4+4(2/16)=1$. Each site has probability $1/2$ of being occupied. A one-site off-diagonal entry would pair two strings differing at that bit alone; no two nonzero amplitudes in a fixed excitation sector can do so. Therefore, with $Q=\ket v\bra v$,
\begin{equation}\label{eq:cuts}
 Q^2=Q,\quad \tr Q=1,\quad
 \tr_{\overline j}Q=I_j/2\quad(j=0,1,2,3).
\end{equation}
Appendix~\ref{app:finite} records the exact matrix and marginal conventions used by the computational and formal checks.

\subsection{Partition function and witness acceptance}
From Table~\ref{tab:spectrum}, or directly from Cao and Zhu's partition function~\cite[Eq.~(9)]{CZ05},
\begin{equation}\label{eq:Z}
 Z_\beta=10+4\cosh(4\beta)+2\cosh(4\sqrt2\,\beta).
\end{equation}
The unique ground energy is $E_0=-4\sqrt2$, so
\begin{equation}\label{eq:Fbeta}
 F_\beta:=\tr(Q\rho_\beta)=\frac{e^{4\sqrt2\,\beta}}{Z_\beta}.
\end{equation}
Equivalently, dividing the partition function by the ground Boltzmann weight gives
\begin{equation}\label{eq:FbetaStable}
\begin{aligned}
 F_\beta^{-1}={}&1+e^{-8\sqrt2\,\beta}
 +2e^{-4(\sqrt2-1)\beta}\\
 &+2e^{-4(\sqrt2+1)\beta}+10e^{-4\sqrt2\,\beta}.
\end{aligned}
\end{equation}
This stable form is useful for both exact bounds and plotting. The witness lower bound for the whole class is
\begin{equation}\label{eq:W}
 W(\beta,p)=\max\{0,F_\beta-1+3p/4\}.
\end{equation}
Figure~\ref{fig:witness} compares this bound with the weaker monogamy relaxation derived in Appendix~\ref{app:comparison}. Both curves are lower bounds on distance; neither is a circuit optimum.

\begin{figure}[tb]
\centering\includegraphics[width=\columnwidth]{figure2_witness.pdf}
\caption{Distance lower bounds for the four-cycle Gibbs state at $p=1/5$. The solid curve uses the same-unitary ceiling $17/20$; the dashed curve uses the monogamy ceiling $89/100$ derived in Appendix~\ref{app:comparison} from established singlet-monogamy structure~\cite{KKR09}. At $\beta=2$ the improvement is exactly $1/25$. Curves are numerical evaluations of the spectral formula. The marked solid-curve value has the separate strict rational certificate~\eqref{eq:rationalF}--\eqref{eq:rationalgap}; no circuit optimization is plotted.}\label{fig:witness}
\end{figure}

\subsection{A one-sided exact certificate}
At $\beta=2$, write
\begin{equation}\label{eq:F2}
\begin{aligned}
 F_2^{-1}={}&1+e^{-16\sqrt2}+2e^{-8(\sqrt2-1)}\\
 &+2e^{-8(\sqrt2+1)}+10e^{-8\sqrt2}.
\end{aligned}
\end{equation}
For an elementary rational bound, exact squaring gives
\begin{equation}\label{eq:sqrtbracket}
 \frac{1414213}{10^6}<\sqrt2<\frac{1414214}{10^6}.
\end{equation}
For $a>0$, the positive degree-64 Taylor sum $S_{64}(a)=\sum_{k=0}^{64}a^k/k!$ is strictly below $e^a$. If $x\ge a$, then $e^{-x}<1/S_{64}(a)$. Using the lower endpoint in~\eqref{eq:sqrtbracket} for each exponent and rounding reciprocals upwards to denominator $10^{12}$ gives
\begin{equation}\label{eq:expU}
\begin{aligned}
 e^{-16\sqrt2}&<149/10^{12},\\
 e^{-8(\sqrt2-1)}&<36381168032/10^{12},\\
 e^{-8(\sqrt2+1)}&<4095/10^{12},\\
 e^{-8\sqrt2}&<12204523/10^{12}.
\end{aligned}
\end{equation}
Every comparison reduces to an exact rational inequality involving $S_{64}$; Appendix~\ref{app:rational} supplies its inputs. Summing with multiplicities yields
\begin{equation}\label{eq:rationalF}
 F_2>\frac{10^{12}}{1072884389633}>\frac{233}{250}.
\end{equation}
At $p=1/5$, Theorem~\ref{thm:main} gives $\tr(Q\tau)\le17/20$. Hence
\begin{equation}\label{eq:rationalgap}
\begin{aligned}
 d(\rho_2,\tau)&>\frac{1760965376239}{21457687792660}\\
 &>\frac{41}{500},
\end{aligned}
\end{equation}
proving Corollary~\ref{cor:thermal}. The first rational gap is approximately $0.0820668747376113$. The actual witness value $F_2-17/20$ is approximately $0.0820671596144537$. These decimals refer to different quantities; strictness in~\eqref{eq:rationalgap} comes from the rational comparisons, not from rounding a numerical exponential.

\subsection{One-site thermal marginals}
The Gibbs state itself has marginal $I/2$ at every site for every $\beta$. Indeed, $H$ commutes with total $Z$ and with $X^{\otimes4}$. The first symmetry removes the one-site $X$ and $Y$ expectations; the second changes the sign of each $Z_j$ and removes its expectation. These symmetries pass to $e^{-\beta H}$.

This thermal marginal statement is separate from~\eqref{eq:cuts}, which concerns the pure witness and is what the fidelity theorem needs. The witness detects a multi-qubit overlap even though every one-site polarization is zero. It does not furnish an efficient experimental measurement scheme by itself.

\section{Scope and comparisons}\label{sec:scope}
\subsection{Restrictions that change the conclusion}
The following examples explain why the assumptions enter the proof.

\emph{The mixed target cut.} For the one-qubit product target $Q=\ket0\bra0$, choosing the input $\ket0$ and identity cleanup gives acceptance $1-p/2$. This exceeds $1-3p/4$ for $p>0$. Purity alone cannot replace the maximally mixed cut in the one-retained-output argument.

\emph{Unitary cleanup and no fresh clean inputs.} An arbitrary two-output reset map could produce a Bell state with fidelity one even at $p=1$, whereas~\eqref{eq:ceiling} would be $1/4$. A fresh clean register carrying the target could likewise be swapped in. These are different resources, excluded by Definition~\ref{def:class}. General CPTP recovery is not interchangeable with a single unitary layer whose auxiliaries all passed through the specified noise.

\emph{The noise representation.} Let $\mathcal G(\rho)=\tfrac14\sum_{P\in\{I,X,Y,Z\}}P^{\otimes4}\rho P^{\otimes4}$. Each one-site marginal channel is complete depolarization, but $\mathcal G$ fixes $\rho_\beta$ for~\eqref{eq:H}: global $X$, $Z$, and hence $Y$ conjugations preserve $H$. Thus local marginal noise parameters do not imply the tensor-product-noise hypothesis. This correlated Pauli law is not a classical replacement-mask channel of~\eqref{eq:masknoise}, and is outside Theorem~\ref{thm:marginal} despite its depolarizing marginal channels. At $\beta=2$ this would directly contradict the independent-noise ceiling at $p=1$.

\emph{Fixed outputs and no postselection.} Classical convex mixtures preserve the inequality. Selection conditioned on measurement outcomes reweights the branches and does not. The successful conditional-filtration protocols of Ali et al.~\cite{ASL25} therefore do not conflict with their deterministic antecedent or with the present theorem.

\emph{Depth.} With two layers, other retained outputs can have backward ancestry overlapping the distinguished block. Commuting all their maps first no longer creates the isolated $A,C,R$ situation used in Section~\ref{sec:blocks}. This is a limit of the reduction, not a proof that two layers achieve the target or a proof that they remain obstructed. We make no depth-two claim.

\subsection{Relaxed and physical sharpness}
The paired $5/4$ bound and the local $1-3p/4$ bound are sharp with a freely supplied mathematical reference. All retained physical wires, by contrast, are noisy before their cleanup blocks. Their attainable reference states form a smaller set. For $p=1$ every physical output is maximally mixed, so a rank-one target on $m$ outputs has acceptance $2^{-m}$, which is much lower than $1/4$ when $m>2$. This endpoint already illustrates why relaxed sharpness does not imply physical sharpness.

A concrete physical baseline for the four-cycle witness is to choose $N=m=4$, input $Q$, and no cleanup gates. This is allowed because the input is arbitrary; all four qubits still undergo noise. With $r=1-p$, its acceptance is
\begin{equation}\label{eq:feasible}
 \tr[Q\D_p^{\otimes4}(Q)]=\frac{1+6r^2+9r^4}{16}.
\end{equation}
Appendix~\ref{app:finite} derives this expression. At $p=1/5$, this yields $5329/10000\le\sup_{\tau\in\Iset_{1/5}^{(1)}(4)}\tr(Q\tau)\le17/20$. The lower endpoint is one feasible overlap, not an optimum or a distance bound. The theorem is a uniform exclusion test over arbitrary global inputs and arbitrarily many noisy auxiliaries. Determining the physical optimum remains open.

\subsection{A narrowly specified spectral relaxation}
A depth-one circuit retaining four qubits has between four and eight relevant noisy ancestors. One can enlarge its cleanup to an arbitrary unitary on those $n$ ancestors and test a rank-$2^{n-4}$ projection before the final trace. King's theorem~\cite{KING03}, followed by H\"older's inequality, gives for every $\alpha>1$
\begin{equation}\label{eq:spectral}
 \tr(Q\tau)\le 2^{(n-4)(1-1/\alpha)}
 \left[(9/10)^\alpha+(1/10)^\alpha\right]^{n/\alpha}.
\end{equation}
For a uniform estimate over $4\le n\le8$, this envelope is worst at $n=8$ and exceeds one for every $\alpha>1$. Appendix~\ref{app:comparison} gives the short all-exponent calculation. Clipping at one makes this particular global-unitary/Schatten/rank relaxation vacuous for the example.

This does not say that all spectral, entropy, Ky Fan, or circuit-aware methods fail. For example, King's multiplicativity is precisely what gives the useful both-retained bound in~\eqref{eq:both}. Its loss in~\eqref{eq:spectral} comes from allowing a global unitary and enough discarded dimensions. The comparisons address different relaxations.

Keeping only the double-replacement loss would give $1-3p^2/4=97/100$ at $p=1/5$, above $F_2$. The two-projector monogamy relaxation gives $1-p/2-p^2/4=89/100$, already a positive separation but weaker than the coupled coefficient bound. Appendix~\ref{app:comparison} records this established monogamy route~\cite{KKR09} to explain the role of the same-unitary information, not as another novelty claim.

\section{Formal coverage and reproducibility}\label{sec:verification}
The retained November 8 companion separates analytic proofs, exact computations, and accepted results in Lean~\cite{LEAN21} and mathlib~\cite{MATHLIB20}. Its coverage is specified by the joined theorem statements, not by a source-file count. The current marginal-reset extension is analytical; no new Lean replay or declarations are claimed.

\subsection{Complex local-channel verification}
The local bridge uses actual complex Pauli matrices and the rotor family
\[
 V=\prod_{i=x,y,z}(c_iI-is_i\sigma_i\otimes\sigma_i),
 \qquad c_i^2+s_i^2=1.
\]
It verifies unitarity, all six opposite-input normalized partial-trace identities, and the doubled-angle coefficient relations. The dual channels are defined by those partial traces of $V^*(O\otimes I)V$, rather than introduced through assumed Pauli eigenvalues. A separate equality identifies their actual blockwise action on the transported Bell target with the bounded Pauli effect. The final theorem proves its operator norm is at most $5/4$ for every finite reference type and every complex rectangular $J$ satisfying $J^*J=I$. The corresponding quadratic-form theorem quantifies over every vector. Thus the physical channel coefficients, complex Pauli signs, reference transport, and effect estimate are connected in the kernel.

The same development checks $Y^{\mathrm T}=-Y$, the complex conjugation in the Bell output-rotation identity, and exact attainment of the $5/4$ norm in the protected-reference relaxation. The latter does not assert attainment in the fully noisy physical class. A generic Hilbert-space compression lemma is also checked, but its presence alone is not a formal infinite-reference channel theorem.

\noindent\scopeflag\quad Completeness of the canonical decomposition for arbitrary two-qubit unitaries, the full local-rotation/circuit assembly, the mixed-state trace interpretation, and the trace-distance variational step remain analytic. The accepted endpoint concerns the explicitly defined canonical rotor family and arbitrary \emph{finite} references. There is no accepted end-to-end Lean theorem whose conclusion is Theorem~\ref{thm:main} or Corollary~\ref{cor:thermal} for the full physical circuit class.

\subsection{Thermal and scalar interfaces}
The retained thermal bridge proves a complete orthonormal sixteen-vector eigenbasis, all eigenvalue multiplicities, and the unique ground-energy ordering. It identifies the original bit-exchange matrix with the actual four-qubit complex Kronecker sum of $XX+YY$ terms. Matrix functional calculus then identifies the ordinary convergent matrix exponential, its trace-normalized Gibbs operator, and its ground-projector acceptance with the scalar expression already bounded by the rational certificate. The exported physical endpoint proves $\operatorname{Re}\tr[Qe^{-2H}/\tr(e^{-2H})]>233/250$ for that explicitly defined Pauli Hamiltonian. Positive semidefiniteness and unit trace of the actual complex Gibbs density are also checked for every real inverse temperature. This closes the earlier matrix-Gibbs identification gap; it does not prove separation from an arbitrary circuit output without the remaining circuit and distance arguments.

The retained companion also proves the real projector identities and all four index-defined mixed cuts. Its branch-weight results are conditional on stated branch inequalities. The correlated-mask, unequal-noise, and imperfect-cut scalar joins in Appendices~\ref{app:correlated}--\ref{app:robustness} retain that distinction; their physical interpretation follows the analytic block argument.

The scalar acceptance theorem gives a non-strict lower bound at the first rational endpoint in~\eqref{eq:rationalF}, then a strict bound above $233/250$ and a strict scalar gap above $41/500$. The analytic positive-Taylor-tail argument also gives strictness at the first endpoint. We do not attribute that stronger endpoint strictness to the formal theorem.

Appendix~\ref{app:evidence} maps the exact modules to these interfaces. The inherited conditioning and small-matrix results are retained unchanged; they do not prove the finite channel or Gibbs theorem. The retained November 8 accepted builds use Lean 4.35.0 and pinned mathlib, with standard axiom closures and no placeholder proofs or custom axioms. False transpose and strengthened-ceiling claims are rejected in addition to the retained negative controls.

Retained exact computations independently reconstruct $H$, verify the spectrum and cuts, and check the rational certificate. Further exact complex checks exercise nonreal reference embeddings and shared input/output rotations. They are finite convention checks, not substitutes for the quantified proof. Figures use deterministic recorded values with Matplotlib~\cite{MPL07} and NumPy~\cite{NUMPY20}; neither numerical curves nor sampled circuits prove the universal bound.

\section{Discussion}\label{sec:discussion}
Proposition~\ref{prop:correlated} retains the earlier sufficient conditional-floor extension. The stronger Theorem~\ref{thm:marginal} removes that conditional premise for arbitrary input-independent classical replacement masks, using individual branch bounds uniform over different exterior states. The floor is componentwise when a classical seed also changes cleanup. Appendix~\ref{app:robustness} records conservative unequal-noise, imperfect-cut, and measurement-calibration corollaries. These do not introduce a new purification mechanism.

The two replacement channels share one unitary. Retaining this relation gives a uniform operator bound despite arbitrary initial correlations. Disjoint blocks make it applicable to a physical noisy circuit; the known XX state supplies a finite witness even when all one-site polarizations vanish.

The open tasks suggested by this result are narrow: determine the physical optimum under the stated all-input-noisy model, improve witnesses for a fixed retained register, or find a different argument capable of handling overlapping layers. None of these is resolved by the relaxed attainment example. The present argument depends on isolated depth-one blocks and a finite Gibbs density matrix; extensions to overlapping layers or infinite-volume states require additional arguments.

\subsection*{Research contributions}
Mark Gladden conceived and directed the AbPh research program at EQP AI, developed its prototype orchestration and controls, and supervised criticism, repair, scoped formalization, and manuscript preparation. OpenAI models contributed substantively to mathematical ideation, derivations, proof drafts, code, literature comparison, criticism, formalization, and writing. AI-generated arguments and evaluations are research contributions and internal checks, not external human peer review. The analytic bridges outside the accepted formal scope have not been independently validated by an external mathematical referee.

\section*{Acknowledgments and availability}
The author acknowledges the researchers cited at the points where their results enter, and the contributors to Lean and mathlib. Citation implies neither participation nor endorsement. EQP AI supported the work through prototype development and shared computational resources.

The accompanying review materials contain the editable manuscript, deterministic figure and exact-certificate scripts, analytic source and claim maps, accepted formal source and build receipts, and a versioned index of the comparison manuscripts. The formal dependency cache is not bundled. The supplied receipts document the accepted environment; a new clean-machine formal build is not claimed here. No public archival release is claimed by this manuscript.

\clearpage\onecolumn
\appendix
\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\input{appendices.tex}
\small
\bibliographystyle{unsrtnat}
\bibliography{references}
\end{document}

%% file: correlated_main.tex
\section{Correlated classical reset patterns}\label{sec:correlated}
We first retain the earlier sufficient extension beyond product noise under a conditional hypothesis on classical replacement labels. Section~\ref{sec:marginal} subsequently removes this conditional premise using stronger separate branch bounds. Fix $p_*\in[0,1]$. Let $R\in\{0,1\}^N$ have a law $\mu$ independent of the input, and define
\begin{equation}\label{eq:masknoise}
 \mathcal N_\mu=\mathbb E_{R\sim\mu}\bigotimes_{i=1}^N\T_i^{R_i},
 \qquad \T_i^0=\Id,\quad\T_i^1=\T_i.
\end{equation}
Cleanup remains a fixed, label-independent disjoint unitary layer, with the same fixed retained register. Neither reset labels nor measurement outcomes control the cleanup.

Correlated mixtures of identity and complete single-qubit replacement also occur in the Haar-averaged circuit-error model of Gonz\'alez-Garc\'ia, Trivedi, and Cirac~\cite[Sec.~II, Eq.~(6)]{GTC22}. Their entangling/uncomputing circuit ensemble generates a particular family of correlated mask laws. Here $\mu$ is arbitrary, and the conclusion is a worst-case target-overlap bound for each fixed allowed cleanup, not a circuit-ensemble average. That representation is an antecedent for the noise model, not a proof of Theorem~\ref{thm:marginal}.

\begin{proposition}[A conditional reset-floor extension]\label{prop:correlated}
Let $Q$ have the pure mixed-cut property of Theorem~\ref{thm:main}, and let $K$ be the one- or two-input block producing that distinguished output. Suppose for each $i\in K$ and every supported exterior pattern $s$ that
\begin{equation}\label{eq:blockfloor}
 \Pr_\mu(R_i=1\mid R_{K^c}=s)\ge p_*.
\end{equation}
Then $\tr[Q\tr_E(U\mathcal N_\mu(\omega)U^*)]\le1-3p_*/4$ for every input $\omega$. A sufficient condition independent of the chosen block is
\begin{equation}\label{eq:fullfloor}
 \Pr_\mu(R_i=1\mid R_{[N]\setminus\{i\}}=u)\ge p_*
\end{equation}
for all sites and supported conditionings. The conclusion survives convex mixtures when each component satisfies the required block condition.
\end{proposition}
Conditioning on the exterior reset mask gives one common, otherwise arbitrary reference state for all local branches. Their weights need not factor: the paired estimate bounds their total by $1-3\min(q_A,q_C)/4$, where $q_A,q_C$ are the conditional reset marginals. The both-retained and singleton cases obey the same ceiling. Appendix~\ref{app:correlated} gives the full argument.

In particular the four-qubit thermal certificate below remains valid at $p_*=1/5$. A concrete nonproduct law on $N=4$ qubits takes independent environmental pairs, each with probabilities $(2/5,1/10,1/10,2/5)$ for $00,01,10,11$. Its one-bit reset marginals are $1/2$, but its full-exterior conditional probabilities are $1/5$ or $4/5$. Cleanup gates need not follow these environmental pairs.

A related unpublished thermal exclusion~\cite{GLADDEN26} uses a conditional reset floor for \emph{terminal} whole-site resets on a different, dimension-four flag--spin system. Here resets precede cleanup, sites are qubits, and the mechanism is the local paired effect rather than shielding and concentration. The conditional-label idea is not claimed as new; the present extension keeps the explicit finite XX witness and the depth-one restriction. A marginal reset floor does not imply~\eqref{eq:blockfloor}, and the new marginal theorem shows that the finite fidelity ceiling nevertheless holds without that conditional hypothesis within this replacement-mask class.

%% file: marginal_reset.tex
\subsection{Unconditional marginal floors suffice}\label{sec:marginal}
The conditional premise above is sufficient but not necessary. A stronger use of the same canonical-channel coefficients bounds each local reset branch uniformly over its own exterior state. It therefore permits arbitrary correlations in the input-independent classical replacement mask, without any conditional floor.

\begin{theorem}[Marginal reset-floor exclusion]\label{thm:marginal}
For the channel~\eqref{eq:masknoise}, let $p_i=\Pr_\mu(R_i=1)$, with no independence or mixing assumption. Retain the fixed, label-independent disjoint one- or two-qubit unitary cleanup and fixed outputs. Let $Q$ be pure with one distinguished retained qubit $B$ having marginal $I_B/2$, and let $K$ be the input block producing $B$. Then, for every input state, including arbitrary entanglement with noisy auxiliaries,
\begin{equation}\label{eq:marginal-ceiling}
 \tr(Q\tau)\le1-\frac34\min_{i\in K}p_i.
\end{equation}
In particular, all-site marginal floors $p_i\ge p_*$ give $1-3p_*/4$. Classical convex mixtures preserve this bound when each component satisfies the same floor on its relevant inputs and identifies the target and retained labels consistently. A floor only after averaging a seed that also changes cleanup is not substituted for this componentwise premise. For any target density matrix $\rho$,
\begin{equation}\label{eq:marginal-distance}
 \tfrac12\norm{\rho-\tau}_1\ge\max\{0,\tr(Q\rho)-1+3p_*/4\}.
\end{equation}
\end{theorem}
\begin{proof}
\emph{Separate local effect bounds.} Fix a two-qubit unitary $U:AC\to BD$ and retain $B$. Define
\begin{align}
 \Lambda_A(x)&=\tr_D[U(x\otimes I_C/2)U^*],\notag\\
 \Lambda_C(x)&=\tr_D[U(I_A/2\otimes x)U^*].
\end{align}
For the pure mixed-cut target on $B$ and a finite reference, let $E_A,E_C$ be the lifted dual effects, with identity on the unused input. We prove state-independent bounds
\begin{equation}\label{eq:separate-effects}
 \begin{gathered}
 0\le E_A\le\alpha_U I,\qquad 0\le E_C\le\beta_U I,\\
 \tfrac14\le\alpha_U,\beta_U\le1,\qquad
 \alpha_U+\beta_U\le\tfrac54.
 \end{gathered}
\end{equation}
Use the inherited analytic canonical decomposition
$U=(L_B\otimes L_D)V(R_A\otimes R_C)$, with
$V=\exp[-i\sum_i\theta_i\sigma_i\otimes\sigma_i]$.
Input rotations conjugate effects, the discarded output rotation disappears, and the common $L_B$ is absorbed into the target Schmidt isometry. These preserve the norms, including at degenerate canonical parameters. Write $c_i=\cos(2\theta_i)$ and $s_i=\sin(2\theta_i)$. The actual opposite-input channel calculation gives the Pauli coefficients $c_jc_k$ and $s_js_k$, where $\{i,j,k\}=\{x,y,z\}$.

Write $Q=(I\otimes J)|\Phi\rangle\langle\Phi|(I\otimes J^*)$ with $J:\mathbb C^2\to R$ isometric, $P_R=JJ^*$, and $F_i=J\sigma_i^T J^*$, retaining the transpose sign of $Y$. In the canonical frame,
\begin{align}
 E_A&=\tfrac14\left[I_{AC}\otimes P_R+\sum_i c_jc_k
 (\sigma_i^A\otimes I_C)\otimes F_i\right],\notag\\
 E_C&=\tfrac14\left[I_{AC}\otimes P_R+\sum_i s_js_k
 (I_A\otimes\sigma_i^C)\otimes F_i\right].
\end{align}
These are positive dual channel images. Each $F_i$ has norm one and support in $P_R$; the effects vanish outside that reference support. The triangle inequality proves the individual bounds with
\begin{equation}
 \alpha_U=\frac{1+\sum_i|c_jc_k|}{4},\qquad
 \beta_U=\frac{1+\sum_i|s_js_k|}{4}.
\end{equation}
Each lies in $[1/4,1]$. For every pair,
$|c_jc_k|+|s_js_k|\le\sqrt{c_j^2+s_j^2}\sqrt{c_k^2+s_k^2}=1$;
summing three pairs proves~\eqref{eq:separate-effects}. These constants depend only on the same fixed unitary, not the state, reference dimension, Schmidt isometry or exterior mask. In particular, the two effects may be tested against different states.

\emph{Full-mask branches.} Fix a full mask. All exterior resets, disjoint gates and output traces commute past operations on $K$ and can be performed first. They yield a normalized state on $K$ and the other retained outputs. Different exterior masks can give different such states, correlated arbitrarily with the local reset pattern. We do not equate these states. Instead the state-uniform bounds apply separately to every branch.
For $K=\{A,C\}$, let $a,b,c,d$ be the unconditional probabilities of no reset, only $C$ reset, only $A$ reset, and both reset, respectively. Thus
\begin{equation}
 a+b+c+d=1,\qquad p_A=c+d,\quad p_C=b+d.
\end{equation}
These probabilities already sum over all exterior masks.

\emph{One retained output.} The branch bounds are $1,\alpha_U,\beta_U,1/4$. For the last, both local inputs become $I_{AC}/4$ independently of their reference; the unitary preserves this maximally mixed state. The retained qubit is $I_B/2$, and $\tr_BQ=P_R/2$ gives acceptance at most $1/4$. Hence
\begin{equation}\label{eq:unconditional-join}
 \tr(Q\tau)\le a+b\alpha_U+c\beta_U+d/4.
\end{equation}
If $b\ge c$, then
$b\alpha_U+c\beta_U=(b-c)\alpha_U+c(\alpha_U+\beta_U)\le b+c/4$.
The bound is therefore $1-3(c+d)/4=1-3\min(p_A,p_C)/4$. If $c\ge b$, exchange the roles to obtain $1-3(b+d)/4$. This uses unconditional weights legitimately because each branch estimate is uniform; it does not exchange a minimum and an expectation of conditional marginals.

\emph{Both outputs retained.} Pull the entire rank-one target through the local unitary and call it $Q'$. A single reset on $A$ has dual effect $I_A/2\otimes\tr_AQ'$, of norm at most $1/2$; the analogous $C$ bound is the same. Two resets have effect $I_{AC}/4\otimes\tr_{AC}Q'$, of norm at most $1/4$. These estimates use purity, not a mixed cut after the pullback, and remain uniform over exterior states. Consequently,
\begin{align}
 \tr(Q\tau)&\le a+(b+c)/2+d/4\notag\\
 &=1-(p_A+p_C)/2+d/4\notag\\
 &\le1-3\min(p_A,p_C)/4,
\end{align}
since $d\le\min(p_A,p_C)$ and $p_A+p_C\ge2\min(p_A,p_C)$.

\emph{Singleton.} A reset followed by a one-qubit unitary leaves $I_B/2$ and acceptance at most $1/4$ by the original mixed cut; no reset gives at most one. The unconditional bound is $1-3p_B/4$. These cases exhaust the allowed blocks. Blocks with no retained output disappear under trace; noisy auxiliaries only enlarge the normalized reference states already allowed. Convexity proves the stated componentwise mixture version, and trace-distance duality for the effect $Q$ proves~\eqref{eq:marginal-distance}.
\end{proof}

\subsection{Examples illustrating the marginal-only hypothesis}\label{sec:marginal-examples}
The existing four-cycle XX Hamiltonian, pure ground-state witness and rational certificate give mixed one-qubit cuts and $\tr(Q\rho_2)>233/250$. No new spectral computation is needed.

For four physical qubits, choose uniformly a mask having exactly one reset. Every marginal is $1/4$. For any block of size at most two, a supported exterior mask containing that reset forces all local reset probabilities to zero. Thus the old conditional-block floor fails. Nevertheless Theorem~\ref{thm:marginal} gives, for every arbitrary four-qubit input and every allowed fixed cleanup retaining the four outputs,
\begin{equation}
 \tr(Q\tau)\le\frac{13}{16},\qquad
 \tfrac12\norm{\rho_2-\tau}_1>\frac{239}{2000}.
\end{equation}
This is an actual reset law outside the former hypothesis, not a claim that hypothesis failure alone supplies a counterexample or an optimal fidelity.

For the previously displayed nonproduct law with pair probabilities $(2/5,1/10,1/10,2/5)$, every marginal is $1/2$. For this four-input/four-output example, the former full-exterior floor $1/5$ gave $17/20$; direct substitution into the marginal theorem gives
\begin{equation}
 \tr(Q\tau)\le\frac58,\qquad
 \tfrac12\norm{\rho_2-\tau}_1>\frac{307}{1000}.
\end{equation}
Cleanup pairs need not follow environmental pairs. All four physical inputs remain noisy; the reference in the proof is not a newly supplied clean physical resource.

\paragraph{Stronger elementary bounds when all outputs are retained.}
The preceding values illustrate the removal of the conditional-floor hypothesis. They are not competitive certificates for these particular examples, and the depth-one theorem is not needed to exclude their thermal target. Both examples have $N=m=4$, with no discarded environment. More generally, on $N$ retained qubits, a branch resetting the set $S$ satisfies
\begin{equation}\label{eq:nodiscard-branch}
 \T_S(\omega)=\frac{I_S}{2^{|S|}}\otimes\tr_S\omega,
 \qquad \norm{\T_S(\omega)}_\infty\le 2^{-|S|}.
\end{equation}
The reduced state has trace one. Unitary invariance and convexity of the operator norm therefore give, for any full-system unitary $U$ and any rank-one projector $Q$,
\begin{equation}\label{eq:nodiscard-bound}
 \tr[QU\mathcal N_\mu(\omega)U^*]
 \le\norm{\mathcal N_\mu(\omega)}_\infty
 \le\mathbb E_\mu 2^{-|S|}.
\end{equation}
No mixed target cut, disjoint-gate structure or depth-one assumption is needed for this observation. Exactly one reset gives the ceiling $1/2$. For one environmental pair in the second law, the expectation is
\[
 \frac25+\frac{1}{10}\frac12+\frac{1}{10}\frac12
       +\frac25\frac14=\frac35;
\]
independence of the two pairs gives the ceiling $(3/5)^2=9/25$. Using $\tr(Q\rho_2)>233/250$ yields, respectively,
\begin{equation}\label{eq:nodiscard-gaps}
 \begin{aligned}
 d(\rho_2,\tau)&>\frac{233}{250}-\frac12=\frac{54}{125},\\
 d(\rho_2,\tau)&>\frac{233}{250}-\frac9{25}=\frac{143}{250}.
 \end{aligned}
\end{equation}
These elementary analytic comparisons are stronger than the direct theorem substitutions above. They do not determine the optimum even for these restricted depth-one examples. The no-discard premise is essential to~\eqref{eq:nodiscard-bound}: partial trace can increase operator norm, so this argument does not supply the same bound for the theorem's arbitrary-auxiliary class with final discard.

The replacement-mask representation is essential. The shared-Pauli law discussed below is not such a channel, despite its depolarizing one-site marginal channels. The theorem asserts nothing about label-dependent control, postselection, coherent correlated errors, overlapping layers, arbitrary depth or the exact physical optimum. Its marginal floor is componentwise if a classical seed also changes cleanup. The extension is analytical, with no new Lean replay or acquisition claim.

%% file: appendices.tex
\section{Canonical reduction and the opposite input}\label{app:canonical}
The main proof imports the standard two-qubit canonical form from Kraus and Cirac~\cite{KC01}. This appendix records the finite-dimensional mechanism and conventions, so that the claim is not tied to a generic gate or to an inverse channel-coordinate formula.

After removing an irrelevant phase, write the gate in a magic Bell basis as a matrix $W\in SU(4)$. In this basis the image of local $SU(2)\times SU(2)$ is $SO(4)$. One way to see surjectivity is that the six local infinitesimal Pauli generators become linearly independent real antisymmetric matrices. They span the six-dimensional Lie algebra of $SO(4)$, and the connected compact group image is all of $SO(4)$. The usual double-cover ambiguity does not affect the decomposition.

Set $M=W^{\mathrm T}W$. This matrix is symmetric and unitary. Writing $M=A+iB$ gives real symmetric matrices with
\begin{equation}\label{eq:AB}
 A^2+B^2=I,\qquad AB=BA.
\end{equation}
Thus one real orthogonal matrix $O$ diagonalizes both $A$ and $B$. Let $D$ be a diagonal unitary square root of $OMO^{\mathrm T}$, and put $K=WO^{\mathrm T}D^*$. Then $K$ is unitary and $K^{\mathrm T}K=I$. Since its inverse is both $K^*$ and $K^{\mathrm T}$, it is real. Therefore $W=KDO$. Choices of diagonal signs and an overall phase put the real orthogonal factors into $SO(4)$ without changing the local-equivalence statement.

The Bell-basis diagonal matrices $I,XX,YY,ZZ$ span the diagonal algebra. Hence $D$ is, up to phase, an exponential of a real linear combination of $XX,YY,ZZ$. Transforming back gives~\eqref{eq:cartan}. Simultaneous diagonalization of commuting real symmetric matrices remains valid when eigenvalues repeat, so no exceptional gate set is removed.

The damping formula must be used in its forward direction. Applying~\eqref{eq:pauliconj} to all three output axes gives
\begin{equation}\label{eq:threeconj}
\begin{aligned}
 V^*(X\otimes I)V={}&c_yc_zX\otimes I-c_ys_zY\otimes Z
                  +s_yc_zZ\otimes Y+s_ys_zI\otimes X,\\
 V^*(Y\otimes I)V={}&c_zc_xY\otimes I-c_zs_xZ\otimes X
                  +s_zc_xX\otimes Z+s_zs_xI\otimes Y,\\
 V^*(Z\otimes I)V={}&c_xc_yZ\otimes I-c_xs_yX\otimes Y
                  +s_xc_yY\otimes X+s_xs_yI\otimes Z.
\end{aligned}
\end{equation}
The normalized trace on $C$ leaves the cosine product, and the normalized trace on $A$ leaves the sine product. All mixed terms have a traceless Pauli on the input being averaged. These are exactly the two opposite-input channels, not two independently selected Pauli maps. The displayed formula agrees with the forward coefficients of Musz et al.~\cite[Eq.~(19)]{MKZ13} and their later use by Pucha\l a et al.~\cite[Eq.~(33)]{PRZ19}. No inverse parametrization is required, so no singular coordinate inversion or branch choice enters the proof.

There are two useful convention checks. First,
\begin{equation}\label{eq:Belltranspose}
 \ket\Phi\bra\Phi=\tfrac14(I\otimes I+X\otimes X-Y\otimes Y+Z\otimes Z)
                 =\tfrac14\sum_{i=0,x,y,z}\sigma_i\otimes\sigma_i^{\mathrm T}.
\end{equation}
Second, $(A\otimes I)\ket\Phi=(I\otimes A^{\mathrm T})\ket\Phi$ for every $2\times2$ matrix $A$. Choosing $A=L_B^*$ produces $\overline{L_B}$ on the reference, as used in the main proof. A missing transpose or an independently chosen output rotation would invalidate the derivation of~\eqref{eq:M}. Exact checks with nonreal isometries in the companion test these conventions; the identities above, rather than those finite checks, establish the general statement.

\section{Exact four-cycle data and partial traces}\label{app:finite}
This appendix reproduces the special case of Cao and Zhu~\cite{CZ05} used by the witness. Let computational basis indices be the binary strings $b_0b_1b_2b_3$. Site labels are cyclic; either consistent endian convention gives the same cycle after relabeling. The bit-exchange construction is
\begin{equation}\label{eq:bitH}
 H\ket b=-2\sum_{(j,k)\in\mathcal E:\,b_j\ne b_k}
             \ket{b\text{ with bits }j,k\text{ exchanged}}.
\end{equation}
Every nonzero matrix entry is an integer. Because unequal-bit exchange preserves Hamming weight, the five excitation-sector characteristic polynomials are
\begin{equation}\label{eq:sectorpoly}
\begin{array}{c|c|c}
\text{Excitation number}&\text{Dimension}&\text{Characteristic polynomial}\\\hline
0&1&t\\
1&4&t^2(t-4)(t+4)\\
2&6&t^4(t^2-32)\\
3&4&t^2(t-4)(t+4)\\
4&1&t.
\end{array}
\end{equation}
For the central sector, order the alternating strings first and the four adjacent-pair strings second. Then
\begin{equation}\label{eq:K24}
 H_2=-2\begin{pmatrix}0_{2\times2}&J_{2\times4}\\J_{4\times2}&0_{4\times4}\end{pmatrix},
\end{equation}
where $J$ is the all-ones matrix. The off-diagonal block has rank one and nonzero singular value $\sqrt8$. Thus $H_2$ has eigenvalues $-2\sqrt8,2\sqrt8$ and four zeros. If the alternating amplitudes are $a$ and the other amplitudes $b$, the eigenvalue equations are $\lambda a=-8b$ and $\lambda b=-4a$. Taking $\lambda=-4\sqrt2$ gives $a=\sqrt2b$ and normalization $2a^2+4b^2=1$, hence $a=1/2$, $b=\sqrt2/4$. This proves~\eqref{eq:v} without a floating eigensolver.

The spectral gap is $4(\sqrt2-1)>0$, since the next eigenvalue is $-4$. It follows from the whole sector decomposition, not merely from the ground-vector identity. The partition function and acceptance formula then follow by the finite-dimensional spectral theorem: the contribution of an eigenvalue $E$ to $Z_\beta$ is its multiplicity times $e^{-\beta E}$, and the ground projector selects the unique $E_0$ term.

For the marginal calculation, define $b^{(k\leftarrow a)}$ by replacing the $k$th bit with $a$. If $z$ ranges over the other three bits, the one-site matrix is
\begin{equation}\label{eq:margindex}
 (Q_k)_{ab}=\sum_{z\in\{0,1\}^3}
     v_{(a,z)_k}\,\overline{v_{(b,z)_k}},\qquad a,b\in\{0,1\}.
\end{equation}
For $a\ne b$, the two basis strings have different excitation numbers, so at least one amplitude vanishes. For $a=b$, the three weight-two strings containing a fixed occupied site have squared amplitudes $1/4,1/8,1/8$, summing to $1/2$; the unoccupied case has the same sum. This proves all four marginals. It also identifies the index-defined sum in the formal development with the ordinary partial trace in the chosen computational basis.

A real coordinate representation suffices for the initial $H,v,Q$ calculation, although the channel theorem acts on arbitrary complex inputs. The extended companion checks a complete real orthonormal eigenbasis and the four index-defined marginal sums, then formally embeds the matrices into the physical complex space. An explicit four-bit basis equivalence identifies the Hamiltonian with the genuine four-factor complex Pauli Kronecker sum. Scalar extension is proved to commute with the standard matrix exponential. The exact computational scripts independently reconstruct the same matrix; these finite checks are separate from the accepted universal identities.

For the physical baseline~\eqref{eq:feasible}, expand $Q$ in the four-qubit Pauli basis. Let $A_w$ be the sum of $\tr(QP)^2$ over Pauli strings $P$ of weight $w$. Depolarization multiplies each such string by $r^w$, so Pauli orthogonality gives $\tr[Q\D_p^{\otimes4}(Q)]=\sum_w A_wr^w/16$. Directly from~\eqref{eq:v}, adjacent pairs have $\langle XX\rangle=\langle YY\rangle=1/\sqrt2$, $\langle ZZ\rangle=-1/2$; opposite pairs have $\langle XX\rangle=\langle YY\rangle=1/2$, $\langle ZZ\rangle=0$. Cross-axis two-site expectations vanish. Thus $A_2=4(1/2+1/2+1/4)+2(1/4+1/4)=6$. Invariance under global $X$ and $Z$, together with reality of $v$, makes every odd-weight expectation zero: the two symmetries require the counts of $X,Y,Z$ to have equal parity, and odd weight then forces an odd number of $Y$ factors. Finally $A_0=1$ and $\sum_w A_w=16\tr(Q^2)=16$, giving $A_4=9$ and~\eqref{eq:feasible}. This baseline is an analytic calculation checked independently in exact arithmetic; it is not an additional Lean theorem.

\section{Rational exponential certificate}\label{app:rational}
We give enough arithmetic to reproduce the strict thermal threshold without trusting decimal transcendental evaluations. Put $\ell=1414213/10^6$ and $u=1414214/10^6$. Direct integer squaring shows $\ell^2<2<u^2$, and positivity gives~\eqref{eq:sqrtbracket}. For $a>0$,
\begin{equation}\label{eq:taylor}
 S_{64}(a)=\sum_{k=0}^{64}\frac{a^k}{k!}<e^a.
\end{equation}
If $x\ge a$ and a positive rational $r$ satisfies $rS_{64}(a)\ge1$, then $e^{-x}<r$. No estimate of a Taylor remainder is needed: positivity of the omitted terms suffices. Table~\ref{tab:certificate} lists the complete certificate.

\begin{table}[ht]
\centering
\caption{Exact positive-Taylor inputs for~\eqref{eq:expU}. Each row satisfies $a\le x$ and $rS_{64}(a)\ge1$ by rational arithmetic. The multiplicity is the coefficient in $F_2^{-1}-1$. The numerators of $r$ are given over a common denominator $10^{12}$.}\label{tab:certificate}
\begin{tabular}{clrr}\toprule
Exponent $x$ & Rational lower argument $a$ & $10^{12}r$ & Multiplicity\\\midrule
$16\sqrt2$ & $1414213/62500$ & 149 & 1\\
$8(\sqrt2-1)$ & $414213/125000$ & 36\,381\,168\,032 & 2\\
$8(\sqrt2+1)$ & $2414213/125000$ & 4\,095 & 2\\
$8\sqrt2$ & $1414213/125000$ & 12\,204\,523 & 10\\\bottomrule
\end{tabular}
\end{table}

The weighted numerator added to $10^{12}$ is
\begin{equation}\label{eq:denarithmetic}
 149+2(36381168032)+2(4095)+10(12204523)=72884389633.
\end{equation}
This gives the first bound in~\eqref{eq:rationalF}. The second comparison follows by cross multiplication, and subtracting $17/20$ gives
\begin{equation}\label{eq:gapfraction}
 \frac{10^{12}}{1072884389633}-\frac{17}{20}
 =\frac{1760965376239}{21457687792660}>\frac{41}{500}.
\end{equation}
The companion's exact script forms the Taylor sums as rational numbers and asserts these comparisons. It also exports the rational quantities in machine-readable form. It never calls an exponential evaluator to decide an exact inequality.

The Lean interface proves $S_{64}(a)\le\operatorname{Real.exp}(a)$, then derives $\operatorname{Real.exp}(-x)\le r$ from $a\le x$ and $rS_{64}(a)\ge1$. Its non-strict endpoint is enough: rational cross multiplication gives $233/250<10^{12}/1072884389633$, so the scalar acceptance is strictly above $233/250$ and its gap strictly above $41/500$. The formal proof therefore does not need the analytic strict Taylor-tail step. This small difference between the two endpoint statements does not affect the headline certificate.

For illustration only, Figure~\ref{fig:certificate} separates the exact rational lower endpoint from the numerical value of the spectral formula. The difference is small, but the roles are different. An additional degree-128 two-sided enclosure in the inherited finite computations brackets the actual acceptance more tightly; the present one-sided certificate is chosen for its smaller proof interface.

\begin{figure}[ht]
\centering\includegraphics[width=0.82\textwidth]{figure3_certificate.pdf}
\caption{The finite certificate at $\beta=2,p=1/5$. Left: the exact noisy-output ceiling $17/20$, the certified target lower endpoint $10^{12}/1072884389633$, and the required separation. Right: the excess above $41/500$, in units of $10^{-6}$, shown on a magnified axis. The rational endpoint is about $0.0820668747376113$; the numerical spectral value is about $0.0820671596144537$. The threshold itself is outside this magnified axis. Marker coordinates are plotted numerically, while the strict comparisons are proved by the rational calculation in this appendix.}\label{fig:certificate}
\end{figure}

\section{Two limited comparison bounds}\label{app:comparison}
\subsection{The two-projector monogamy relaxation}
The comparison state~\eqref{eq:joint} yields a bound without using that $\Lambda_A,\Lambda_C$ come from the same unitary. On two output qubits $A',C'$ and the active reference qubit, let $P$ project onto a Bell state on $A'R$ and act as identity on $C'$, and let $S$ do the reverse. Direct Bell contraction gives
\begin{equation}\label{eq:PSP}
 PSP=\frac14P,\qquad SPS=\frac14S.
\end{equation}
Thus $\norm{PS}=1/2$. The two-projection bound $\norm{P+S}\le1+\norm{PS}$ gives $\norm{P+S}\le3/2$. Here one can also diagonalize the two-dimensional principal-angle blocks to get eigenvalues $1\pm1/2$ on the nontrivial paired subspaces. Both effects vanish on the orthogonal complement of the target's reference range. This is the established two-receiver Bell/singlet-monogamy structure studied by Kay, Kaszlikowski, and Ramanathan~\cite{KKR09}.

Substituting $f_A+f_C\le3/2$ into~\eqref{eq:weighted} yields
\begin{equation}\label{eq:oldceiling}
 (1-p)^2+\frac32p(1-p)+\frac14p^2
 =1-\frac p2-\frac{p^2}{4}.
\end{equation}
At $p=1/5$ this is $89/100$. Since $F_2>233/250$, it gives a distance strictly greater than $21/500$. The same-unitary bound improves this ceiling by $p(1-p)/4$, which is $1/25$ at the example point. The improvement comes from the forward coefficient relation, not from treating the two channels or the two reference states as freely optimizable.

\subsection{The global-unitary Schatten and rank envelope}
For four retained outputs, every disjoint block with at least one retained output contributes at most two ancestors. Blocks with none trace away. Thus the number of relevant physical input qubits is $4\le n\le8$. Their reduced input is still arbitrary, regardless of correlations with the removed factors.

Let $\nu_\alpha(\Phi)$ be the maximum output Schatten $\alpha$-norm of a channel. King's multiplicativity theorem~\cite[Theorem~3]{KING03} gives, at $p=1/5$,
\begin{equation}\label{eq:kingnorm}
 \norm{\D_{1/5}^{\otimes n}(\eta)}_\alpha
 \le\left[(9/10)^\alpha+(1/10)^\alpha\right]^{n/\alpha}.
\end{equation}
Enlarge the actual disjoint cleanup to any $n$-qubit unitary. Pulling back the target effect before discarding gives a projection of rank $r=2^{n-4}$. H\"older's inequality with conjugate exponent $\alpha/(\alpha-1)$ gives~\eqref{eq:spectral}. This is a valid upper bound for every fixed $n$, albeit potentially larger than one.

Define binary R\'enyi entropy in bits by
\begin{equation}\label{eq:Renyi}
 H_\alpha(q)=\frac{\log_2(q^\alpha+(1-q)^\alpha)}{1-\alpha}.
\end{equation}
The logarithm base two of the right-hand side of~\eqref{eq:spectral} is
\begin{equation}\label{eq:logenv}
 (1-1/\alpha)\bigl[n(1-H_\alpha(1/10))-4\bigr].
\end{equation}
Since $0\le H_\alpha\le1$, this is nondecreasing in $n$. A bound uniform over all allowed ancestor counts must allow $n=8$. Also $H_\alpha(q)\le h_2(q)$ for $\alpha>1$, where $h_2$ is binary Shannon entropy. The needed strict comparison is
\begin{equation}\label{eq:entropyinteger}
 h_2(1/10)<\frac12
 \quad\Longleftrightarrow\quad
 10^{20}<2^{10}9^{18}.
\end{equation}
It follows by writing $h_2(1/10)=\log_2 10-(9/10)\log_2 9$, multiplying by $20$, and exponentiating. The integer inequality is exact. Therefore~\eqref{eq:logenv} is positive at $n=8$ for every finite $\alpha>1$; the $\alpha=\infty$ limit is positive too. The entire specified uniform envelope clips to the trivial bound one. This calculation does not address a circuit that discards fewer ancestors, nor any tighter spectral or circuit-aware relaxation.

\input{correlated_proof.tex}

\input{robustness.tex}

\section{Evidence map and reproduction instructions}\label{app:evidence}
Table~\ref{tab:evidence} records the earlier scalar and real-coordinate companion, retained unchanged. Its module-local exclusions must not be confused with the additional joined complex verification below. Names refer to the accompanying source tree, not to an assertion that the whole physical result has been formalized. The earlier source inventory and the inherited conditioning results remain separately recorded in the evidence package.

\begin{table}[ht]
\centering\small
\caption{Earlier formal ingredients and their module-local interfaces. The additional joined physical results are described below.}\label{tab:evidence}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{0.24\textwidth}>{\raggedright\arraybackslash}p{0.34\textwidth}>{\raggedright\arraybackslash}X@{}}\toprule
Earlier module & What is established & What is not established by that module\\\midrule
\texttt{PairedCoefficientBound} & Unit-circle Cauchy--Schwarz inequality, three-axis sum, scalar $5/4$ consequence. & The physical channel coefficients, operator lifting, common rotation, or arbitrary-reference conclusion.\\[4pt]
\texttt{BranchWeights} & Exact weights, comparison for $0\le p\le1$, conditional branch bound, $17/20$ and strict-gap arithmetic, product-cut control. & The physical validity of branch hypotheses or disjoint-block circuit reduction.\\[4pt]
\texttt{FourCycleData} & Explicit real Hamiltonian and vector identities, normalization, eigenvalue, outer-product idempotence and trace. & Complete spectrum, eigenvalue multiplicities, or unique-ground identification.\\[4pt]
\texttt{MarginalCertificate} & Four index-defined cuts and their $\sqrt2$ instantiation equal $I/2$. & A general quantum partial-trace library or Gibbs-state marginal theorem.\\[4pt]
\texttt{PositiveTaylorBound} & Actual real-exponential Taylor lower bound and negative-exponential upper interface. & A matrix exponential or a thermal interpretation.\\[4pt]
\texttt{ThermalRationalCertificate} & Rational square-root and Taylor bounds; scalar spectral acceptance $>233/250$ and scalar witness gap $>41/500$. & Identification with $\tr(Q\rho_2)$ or half trace distance from physical circuit outputs.\\\bottomrule
\end{tabularx}
\end{table}

\input{formal_bridges.tex}

Representative declarations include \texttt{paired\_coefficient} and \texttt{scalar\_witness\_gap}, in namespace \texttt{C163}. The exported theorem types, not their informal names, determine the accepted hypotheses. The source inventory and hash bindings accompany the build receipts.

\noindent\scopeflag\quad In particular, there is no accepted Lean theorem whose conclusion is Theorem~\ref{thm:main} or Corollary~\ref{cor:thermal} in the physical model. The unformalized bridges have complete analytic arguments in this manuscript, but a missing formal bridge and a missing mathematical proof are different claims.

Reproduction uses Lean 4.35.0, commit \texttt{eb6cafb7290e8bd5f2937522d8d804f58f02bafc}, mathlib checkout \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}, and existing pinned dependencies. Audited axiom closures contain only the usual subset of \texttt{propext}, \texttt{Classical.choice} and \texttt{Quot.sound}. Run \texttt{python3 code/build.py} for the manuscript, exact arithmetic and figures. The companion-root script \texttt{code/replay\_formal.sh} rebuilds the current candidate sources in an empty output directory against those installed dependencies. The accompanying README and current review reports give requirements, commands, primary-source paths and executed checks. The standalone companion contains the accepted formal source, exact computations, and the retained full primary comparison papers. Symbolic computations are separate from Lean; floating-point curves do not certify strictness. No clean-machine reproduction or exhaustive novelty clearance is claimed.

%% file: correlated_proof.tex
\section{Conditioning correlated reset labels}\label{app:correlated}
Fix the exterior mask $s$ in Proposition~\ref{prop:correlated}. Apply its replacement maps, all disjoint gates outside $K$, and their prescribed discards to the input. They commute with the operations on $K$ and yield a normalized state $\eta_s$ on $K$ and the other retained outputs. This is the same state for every reset pattern within $K$: the noise labels are independent of the input, the exterior mask is fixed, and cleanup does not depend on the labels. Correlations of the reset labels enter only through the conditional local probabilities. Entanglement of $\eta_s$ is unrestricted.

For $K=\{A,C\}$ write $a,b,c,d$ for the conditional probabilities of no reset, reset $C$ only, reset $A$ only, and both resets. They are nonnegative and sum to one. The conditional marginals are $q_A=c+d$ and $q_C=b+d$. If exactly one output is retained, the earlier common-state bounds give $f_0,f_A,f_C\le1$, $f_A+f_C\le5/4$, and $f_{AC}\le1/4$. If $b\ge c$,
\begin{align}
 b f_A+c f_C&=(b-c)f_A+c(f_A+f_C)\le b+c/4,\\
 a f_0+b f_A+c f_C+d f_{AC}&\le a+b+c/4+d/4
 =1-3q_A/4.\label{eq:jointmaskbound}
\end{align}
Exchanging $b,c$ proves the uniform bound $1-3\min(q_A,q_C)/4$. The calculation makes no product-weight assumption. Identity or swap still attains this local protected-reference relaxation by retaining the less frequently reset input; no physical-optimum claim for the XX target follows.

If both outputs are retained, pull the pure target through the gate as in~\eqref{eq:pullback}. The single-reset effects have norms at most $1/2$ and the double-reset effect at most $1/4$, so
\begin{equation}
 f\le a+\frac{b+c}{2}+\frac d4
 =1-\frac{q_A+q_C}{2}+\frac d4
 \le1-\frac34\min(q_A,q_C),
\end{equation}
since $d\le\min(q_A,q_C)$. The stronger product-noise expression $(1-p/2)^2$ is not asserted for this case. For a singleton, the mixed-cut property gives reset acceptance at most $1/4$, hence $f\le1-3q/4$ for its conditional reset probability $q$.

The block condition makes every required conditional marginal at least $p_*$. Averaging over exterior masks proves the result, and then averaging over admissible circuit components preserves it. The full-exterior condition implies the block condition by averaging over the other bit within $K$, on supported events. Finally, the same projector test and variational inequality~\eqref{eq:variational} give the four-cycle distance certificate.

This extension concerns input-independent \emph{classical replacement masks}. It supplies no statement for coherent environmental noise, label-dependent recovery, overlapping cleanup layers, or postselected preparation. The companion's \texttt{CorrelatedBranchWeights} checks the joint-weight algebra and common-floor implication. The conditional-state and circuit interpretation in this appendix remains analytic.

%% file: robustness.tex
\section{Unequal noise and imperfect target cuts}\label{app:robustness}
The same local argument gives two continuity extensions. They retain independent noise, a fixed output register, and disjoint unitary blocks of size at most two. They do not improve the depth regime or determine the physical optimum.

\begin{proposition}[Unequal independent input noise]\label{prop:unequal}
Suppose the independent depolarizing probability of each physical input is at least $p_*\in[0,1]$. For every pure target with a maximally mixed one-qubit marginal, any allowed depth-one output satisfies $\tr(Q\tau)\le1-3p_*/4$.
\end{proposition}
\begin{proof}
For a distinguished two-input block let its rates be $p,q$, with $p\le q$. The single-replacement weights are $b=(1-p)q$ and $c=p(1-q)$, so $b\ge c$. With the conventions of Section~\ref{sec:blocks}, the paired estimate and $f_A\le1$ give
\[
 bf_A+cf_C=(b-c)f_A+c(f_A+f_C)\le b+\frac c4.
\]
The no-replacement and double-replacement bounds therefore yield
\[
 (1-p)(1-q)+b+\frac c4+\frac{pq}{4}=1-\frac{3p}{4}.
\]
Exchanging $p,q$ gives the bound with $\min(p,q)$. If both outputs are retained, the replacement argument instead gives $(1-p/2)(1-q/2)\le(1-p/2)^2\le1-3p/4$. A singleton has the corresponding one-input bound. Every distinguished input rate is at least $p_*$, and convex mixtures preserve the result.
\end{proof}
The local protected-reference constant $1-3\min(p,q)/4$ is sharp: identity or swap retains the less noisy input, initially entangled with the freely supplied reference. This does not prove sharpness in the fully noisy physical class. Proposition~\ref{prop:unequal} says that equality of the noise rates is unnecessary, while the present proposition retains independent noise; Proposition~\ref{prop:correlated} gives the retained sufficient conditional criterion for correlated reset masks; Theorem~\ref{thm:marginal} now supplies the stronger marginal-only criterion in that replacement-mask class. Equivalently, for $p_*<1$, one may factor each $\D_{p_i}=\D_{p_*}\circ\D_{r_i}$ with $r_i=(p_i-p_*)/(1-p_*)$ and absorb the extra independent noise into the arbitrary input. The endpoint $p_*=1$ is complete replacement. This composition observation makes clear that the extension is a corollary of the same model.

\begin{proposition}[Imperfectly mixed witness cut]\label{prop:imperfect}
Let $Q$ be pure and let the largest eigenvalue of one of its one-qubit marginals be at most $(1+\delta)/2$, with $0\le\delta\le1$. Under the uniform-noise model of Definition~\ref{def:class},
\begin{equation}\label{eq:robustcut}
 \tr(Q\tau)\le\min\!\left\{1,\,1-\frac{3p}{4}+\frac{\delta p(5-4p)}4\right\}.
\end{equation}
\end{proposition}
\begin{proof}
Choose Schmidt bases and write $\ket\psi=(I\otimes J)\ket\Phi$, where the two columns of $J$ are $\sqrt{2\lambda_j}\ket{r_j}$. Then $\norm{J}^2=2\max_j\lambda_j\le1+\delta$; $J$ need not be isometric. Congruence of the Bell paired effect by $I_{AC}\otimes J$ bounds the paired sum by $5(1+\delta)/4$. The double-replacement acceptance is at most $(1+\delta)/4$, and the no-replacement acceptance is at most one. Thus
\[
 (1-p)^2+\frac54(1+\delta)p(1-p)+\frac14(1+\delta)p^2
 =1-\frac{3p}{4}+\frac{\delta p(5-4p)}4.
\]
For a singleton the bound is $1-3p/4+\delta p/4$, no larger than the displayed expression. The both-retained bound $(1-p/2)^2$ is no larger than its value at $\delta=0$. This exhausts the same physical block patterns.
\end{proof}
At $p=1/5$, the penalty is $21\delta/100$. If $\tr(Q\rho)>233/250$, the resulting distance certificate is $d(\rho,\tau)>41/500-21\delta/100$, positive when $\delta<41/105$. The imbalance concerns the \emph{witness} marginal, not the target state's local polarization. This is a conservative continuity corollary, not a sharp theorem for every Schmidt spectrum.

For a calibrated implemented effect $0\le E\le I$ with $\norm{E-Q}\le\epsilon$ and a prepared state $\sigma$ with $d(\sigma,\rho_2)\le\zeta$, the observable acceptance contrast obeys
\begin{equation}\label{eq:calibrated}
 \tr(E\sigma)-\tr(E\tau)>\frac{41}{500}-2\epsilon-\zeta.
\end{equation}
Indeed, $\tr(E\sigma)\ge F_2-\epsilon-\zeta$ and $\tr(E\tau)\le17/20+\epsilon$. The intrinsic state separation has the stronger calibration-independent bound $d(\sigma,\tau)>41/500-\zeta$. Equation~\eqref{eq:calibrated} is only a worst-case error budget; it supplies neither an apparatus nor a sample count.

%% file: formal_bridges.tex
\subsection{Joined complex channel verification}\label{app:channeljoin}
The retained November 8 complex path is
\[
 \texttt{PhysicalCartanChannels}\longrightarrow
 \texttt{PhysicalBellJoin}\longleftarrow
 \texttt{ComplexChannelBridge}.
\]
Here the arrows denote actual Lean imports and theorem invocations. The first module defines the two normalized partial traces of $V^*(O\otimes I)V$ and verifies their action on $X,Y,Z$. The second forms their blockwise action on $Q_J=(I\otimes J)\ket\Phi\bra\Phi(I\otimes J)^*$, embedded on opposite inputs with one common reference. It proves equality with the effect bounded by the third module, rather than reusing an informal identification.

Precisely, for any finite reference index type $r$, any complex $r\times2$ matrix $J$ with $J^*J=I$, and all six real rotor parameters satisfying the three unit-circle equations, the exported theorem \texttt{physicalPairedEffect\_norm\_le} establishes $\norm{M_{V,J}}_{2\to2}\le5/4$. The operator norm is the genuine Euclidean operator norm, not an entrywise matrix norm. The exported quadratic-form theorem establishes $\operatorname{Re}\langle z,M_{V,J}z\rangle\le(5/4)\norm z^2$ for every complex vector $z$.

The proof first certifies the three Pauli matrices and their transposes, the Bell projector and its complex output-rotation identity, and the six unit-norm Pauli factors in the eight-dimensional core effect. It combines their operator norms with the unit-circle coefficient estimate, then applies rectangular isometric congruence. The identity-channel core has an explicitly checked eigenvector attaining $5/4$, providing a genuine matrix sharpness check. The negative controls deliberately assert the wrong transpose or the false unit ceiling and are rejected by the kernel.

\texttt{HilbertCompression} proves a general continuous-linear-map compression inequality on complex Hilbert spaces. It does not connect arbitrary infinite-dimensional physical channels to this finite matrix endpoint. Likewise, \texttt{RobustBranchWeights} verifies the weighted scalar implications used in Appendix~\ref{app:robustness}; it does not assume or separately formalize the physical validity of its branch premises.

\subsection{Joined finite Gibbs verification}\label{app:gibbsjoin}
The thermal path begins with the same index-defined $H$ and $Q$ used by the earlier companion. A proved table identity reduces the finite arithmetic. The explicit $16\times16$ matrix $S$ satisfies
\[
 S^{\mathrm T}S=SS^{\mathrm T}=I,\qquad
 H=S\operatorname{diag}(-4\sqrt2,4\sqrt2,-4,-4,4,4,0,\ldots,0)S^{\mathrm T}.
\]
Its first column is exactly~\eqref{eq:v}; all other diagonal energies are strictly larger than the first. Row/column helper modules are cached compilation units, and the final assembly imports and invokes every required lemma. They are not additional hypotheses about a basis that has not been constructed.

\texttt{GibbsAnalyticBridge} proves, for every real $\beta$, the equality between Lean's standard power-series matrix exponential and the full sixteen-term spectral sum, positivity and trace normalization of the resulting real Gibbs operator, and its ground-projector acceptance. At $\beta=2$ it factors out the ground Boltzmann weight and proves equality to the exact scalar denominator in~\eqref{eq:F2}. The strict rational acceptance bound follows by invoking the retained exponential certificate.

\texttt{ComplexGibbsBridge} proves that entrywise extension from real to complex matrices commutes with the ordinary matrix exponential and trace, not merely with an assumed spectral definition. \texttt{FourQubitPauliHamiltonian} independently identifies the matrix with the four-qubit Kronecker Pauli Hamiltonian under an explicit binary-index equivalence. Finally, \texttt{PhysicalThermalJoin} imports both paths and proves
\[
 \frac{233}{250}<\operatorname{Re}\tr\!\left[
 Q\,\frac{\exp(-2H_{XX})}{\tr\exp(-2H_{XX})}\right],
 \qquad H_{XX}=-\sum_{jk\in\mathcal E}(X_jX_k+Y_jY_k).
\]
Here the theorem conclusion contains the actual complex matrix exponential and its actual trace normalization. No scalar acceptance or Gibbs-spectrum equality is assumed as a premise. The corresponding witness gap above $17/20$ is also checked. The final \texttt{ComplexGibbsPositivity} and \texttt{PhysicalGibbsPositivity} joins also establish positive semidefiniteness and trace one of this actual complex Gibbs density for every real $\beta$, by a complex spectral congruence with positive weights. Its interpretation as half trace distance from the full physical circuit class still uses the analytic ceiling and variational arguments described in the main text.